\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\OPT}{\mathrm{OPT}}

\newcommand{\E}{\mathbb{E}}

\newcommand{\eps}{\varepsilon}

\title{Randomization Helps Non-Clairvoyant Scheduling\\with a Predicted Order}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study preemptive single-machine scheduling to minimize the total completion time when the sizes of the jobs are unknown until a job completes and the algorithm receives only a predicted order of the jobs. An algorithm is $(1+\eps)$-consistent if its expected cost is at most $(1+\eps)\OPT$ when the predicted order is correct, and $(1+\delta)$-robust if it is at most $(1+\delta)\OPT$ for every instance. Deterministic algorithms obey an exact trade-off in this model, and whether randomization helps with an order alone was left open. We show that it does. For two jobs we determine the randomized trade-off exactly: the extra costs $\eps\,\OPT$ on correct and $\delta\,\OPT$ on wrong predicted orders are achievable if and only if $\eps+\delta+3\sqrt{\eps\delta}\ge 1$, which is strictly better than the best deterministic trade-off, even for deterministic algorithms that see predicted sizes, for every consistency $1+\eps$ with $\eps\in(0,1/3]$. For any number of jobs we give a randomized algorithm that is $(1+b/3)$-consistent and $(2+K/\sqrt b)$-robust for every $b\in(0,1)$, with $K<1.4864$. At consistency $1+\eps$ its robustness is at most $2+0.8582\,\eps^{-1/2}$, which is below the best deterministic robustness that is valid for all numbers of jobs when $\eps<0.0063$.
\end{abstract}

\section{Introduction}

In non-clairvoyant scheduling on one machine, $n$ jobs with unknown sizes $p_1,\dots,p_n$ must be processed with preemption, and the algorithm learns the size of a job only when the job completes. The objective is the total completion time $\sum_j C_j$. Round-Robin is $(2-2/(n+1))$-competitive, which is optimal among deterministic algorithms, and every randomized algorithm without predictions has ratio at least $2-4/(n+3)$ \cite{MPT94}. In the model of learning-augmented algorithms the algorithm also receives a prediction. We consider the weakest natural prediction, an order of the jobs, in which the jobs are predicted to appear by non-decreasing size \cite{LM22}. The order is \emph{correct} if $p_1\le\dots\le p_n$, and then following it is optimal.

Let $\OPT=\sum_{i}(n-i+1)\,p_{(i)}$ be the cost of the shortest-first schedule, where $p_{(1)}\le\dots\le p_{(n)}$ are the sizes in sorted order. For a randomized algorithm and an oblivious adversary, the expected cost is compared with $\OPT$. The algorithm is \emph{$(1+\eps)$-consistent} if its expected cost is at most $(1+\eps)\OPT$ on every instance in which the predicted order is correct, and \emph{$(1+\delta)$-robust} if it is at most $(1+\delta)\OPT$ on every instance and every prediction.

\paragraph{Previous best bounds.} For deterministic algorithms the exact trade-off between consistency and robustness is known \cite{BP26}: a robustness $R>2$ can be combined with the consistency $c(R)=R\bigl(1-(1-\tfrac{R+2}{R^{2}})^{R/(R+2)}\bigr)$ and not with a smaller one. Writing $R^{\det}(\eps)$ for the solution of $c(R)=1+\eps$, one has $R^{\det}(\eps)=\eps^{-1/2}+1/6+O(\sqrt\eps)$ \cite{BP26}. For two jobs the best deterministic trade-off with predicted sizes is $\delta=1/(1+6\eps)$ for $\eps\le1/3$ \cite{WZ20}; as a lower bound it holds for deterministic algorithms with an order alone as well. With predicted sizes a randomized algorithm with robustness $(3\eps)^{-1/2}+O(1)$ at consistency $1+\eps$ is known \cite{BP26}. Whether randomization helps when only an order is predicted was stated as open \cite{BP26}. A recent preprint announces a randomized robustness of order $\eps^{-1/3}$ for predicted sizes \cite{CR26}. For an order alone we know of no randomized trade-off better than the deterministic one.

\paragraph{Results.} We show that randomization helps with an order alone.

\begin{theorem}\label{thm:two}
For two jobs with a predicted order, call an algorithm an $(\eps,\delta)$-algorithm if its expected cost exceeds $\OPT$ by at most $\eps\,\OPT$ on every instance with a correct predicted order and by at most $\delta\,\OPT$ on every instance with a wrong predicted order. An $(\eps,\delta)$-algorithm exists if and only if
\[
\eps+\delta+3\sqrt{\eps\delta}\;\ge\;1 .
\]
Consequently, for every $\eps\ge0$ the best robustness at consistency $1+\eps$ is $1+\max(\delta^*(\eps),1/5)$, where $\sqrt{\delta^*(\eps)}=\bigl(\sqrt{4+5\eps}-3\sqrt\eps\bigr)/2$ for $\eps\le1$ and $\delta^*(\eps)=0$ for $\eps>1$.
\end{theorem}

For two jobs no deterministic algorithm, even one that sees predicted sizes, has consistency $1+\eps$ and robustness better than $1+\delta_d$ with $\delta_d=1/(1+6\eps)$ for $\eps\le1/3$ \cite{WZ20}. The randomized robustness is strictly smaller for every $\eps\in(0,1/3]$. At consistency $1.1$ the robustness is $1.3438$ instead of $1.625$, and at consistency $1.2$ it is $1.2$ instead of $1.4545$. Without predictions the randomized ratio for two jobs is at least $6/5$ \cite{MPT94}, which is the point $\eps=\delta=1/5$ of the curve and the reason for the term $1/5$ above.

\begin{theorem}\label{thm:many}
For every $n$ and every $b\in(0,1)$ there is a randomized algorithm for $n$ jobs with a predicted order that is $(1+b/3)$-consistent and $(2+K/\sqrt b)$-robust, where
\[
K^{2}=1+\int_{1}^{\infty}\max\Bigl(s^{-4},\tfrac12\bigl(\tfrac2s-\tfrac1{s^{2}}\bigr)^{2}\Bigr)\,ds=2.2091\ldots,\qquad K=1.48632\ldots<1.4864 .
\]
\end{theorem}

Taking $b=3\eps$ (for $\eps<1/3$) gives consistency $1+\eps$ and robustness at most $2+(K/\sqrt3)\,\eps^{-1/2}\le 2+0.8582\,\eps^{-1/2}$. Let $R^{\det}(\eps)$ be the best deterministic robustness at consistency $1+\eps$ that is valid for all numbers of jobs, the solution of $c(R)=1+\eps$ of \cite{BP26}. It is larger than $2+0.8582\,\eps^{-1/2}$ for all $\eps<0.0063$ (this is a numerical comparison with the closed form of $c(R)$; the two curves with the exact constant $K/\sqrt3$ cross at $\eps=0.006383$). For example at $\eps=10^{-3}$ the deterministic robustness is $31.81$ and the new algorithm gives at most $29.14$, and at $\eps=10^{-4}$ the values are $100.17$ and $87.82$. The guarantee of Theorem~\ref{thm:many} holds for every number $n$ of jobs, which is the setting of $R^{\det}$; for a fixed small $n$ the deterministic trade-off is better than $R^{\det}$ \cite{LCL26} and Theorem~\ref{thm:many} gives no gain (following the predicted order is $1$-consistent and $n$-robust).

\paragraph{Scope.} The exact trade-off for more than two jobs is not determined here. For $\eps\ge0.0064$ Theorem~\ref{thm:many} does not improve $R^{\det}$. Whether consistency $1+o(1)$ and robustness $2+o(1)$ can be achieved simultaneously is open. With predicted sizes the randomized algorithm of \cite{BP26} is better than ours by a constant factor in front of $\eps^{-1/2}$, and a preprint \cite{CR26} announces a randomized robustness of order $\eps^{-1/3}$ for predicted sizes; Theorem~\ref{thm:many} uses the order only.

\section{Preliminaries}\label{sec:prelim}

Jobs have positive sizes. Let $w_{ij}$ be the amount of work done on job $i$ before job $j$ completes (so $w_{ij}=p_i$ if $i$ completes first). Then $C_j=p_j+\sum_{i\ne j}w_{ij}$, so
\begin{equation}\label{eq:cost}
\sum_jC_j=\sum_jp_j+\sum_{\{i,j\}}(w_{ij}+w_{ji}),\qquad \OPT=\sum_jp_j+\sum_{\{i,j\}}\min(p_i,p_j),
\end{equation}
where the sums run over unordered pairs. For a pair with $p_i\le p_j$ we have $w_{ij}\le p_i$ and $w_{ji}\le p_i+(w_{ji}-p_i)^+$, hence
\begin{equation}\label{eq:pair}
w_{ij}+w_{ji}\le 2p_i+x_{ij},\qquad x_{ij}:=(w_{ji}-p_i)^+ ,
\end{equation}
where $x_{ij}$ is the work done on the larger job $j$ beyond the level $p_i$ before $i$ completes. Summing, the cost of any schedule satisfies
\begin{equation}\label{eq:excess}
\sum_jC_j\;\le\;2\,\OPT+\mathrm{Excess},\qquad \mathrm{Excess}:=\sum_{\{i,j\}:\,p_i<p_j}x_{ij}.
\end{equation}
For two jobs a non-clairvoyant deterministic algorithm learns nothing before the first completion, so it is a monotone path $(e_1(t),e_2(t))$ of the elapsed times with $e_1+e_2=t$, followed by the unique sensible continuation (run the remaining job alone). A randomized algorithm is a distribution over such paths. Throughout, sizes are scaled freely: all statements are invariant under multiplying every size by a constant.

\section{Two jobs: the exact trade-off}\label{sec:two}

Job~$1$ is predicted to be shorter. For sizes $(a,b)$ the optimum is $2\min(a,b)+\max(a,b)$. The order is correct if $a\le b$.

\subsection{The algorithm}

For $L\in[0,\infty]$ let the \emph{ray} $\rho_L$ be the path with $e_2=Le_1$ until a job completes, then the other job alone; $\rho_0$ runs job~$1$ to completion first and $\rho_\infty$ runs job~$2$ first. For sizes $(1,t)$ the cost of $\rho_L$ is $2+t+L$ if $L<t$ (job $1$ completes first) and $2t+1+t/L$ if $L\ge t$ (job $2$ completes first). Subtracting $\OPT$ gives the extra cost over the optimum:
\begin{equation}\label{eq:rays}
\text{wrong order }(t\le1):\ \begin{cases}1-t+L,&L<t,\\ t/L,&L\ge t,\end{cases}\qquad
\text{correct order }(t\ge1):\ \begin{cases}L,&L<t,\\ t-1+t/L,&L\ge t.\end{cases}
\end{equation}

Given $\eps,\delta>0$ with $\eps+\delta+3\sqrt{\eps\delta}=1$ put $q=3\sqrt{\eps\delta}=1-\eps-\delta$ and $L_0=\sqrt{\eps/\delta}$. The algorithm runs $\rho_0$ with probability $\delta$, $\rho_\infty$ with probability $\eps$ and $\rho_{L_0}$ with probability $q$.

\begin{proposition}\label{prop:ub2}
This algorithm is an $(\eps,\delta)$-algorithm.
\end{proposition}

\begin{proof}
Note $qL_0=3\eps$ and $q/L_0=3\delta$. Assume first $L_0\le1$. By scaling take the sizes $(1,t)$.

\emph{Correct order, $t\ge1$.} The extra cost of $\rho_0$ is $0$ and that of $\rho_\infty$ is $t-1$. The ray $\rho_{L_0}$ has extra cost $L_0$ for $L_0<t$ and, in the tie $L_0=t=1$, also $1=L_0$. The expected excess is $\eps(t-1)+qL_0=\eps(t-1)+3\eps=\eps(t+2)=\eps\,\OPT$.

\emph{Wrong order, $t\le1$.} The extra cost of $\rho_0$ is $1-t$ and that of $\rho_\infty$ is $0$. If $t\le L_0$ the ray has extra cost $t/L_0$ and the expected extra cost is $\delta(1-t)+qt/L_0=\delta(1-t)+3\delta t=\delta(1+2t)=\delta\,\OPT$. If $t>L_0$ the ray has extra cost $1-t+L_0$ and the expected extra cost is $\delta(1-t)+q(1-t+L_0)$, which decreases in $t$ and equals $\delta(1+2L_0)$ at $t=L_0$; hence it is below $\delta(1+2t)=\delta\,\OPT$.

So the consistency is $1+\eps$ and, in the wrong-order case, the extra cost is at most $\delta\,\OPT$. The case $L_0>1$ follows by exchanging the names of the two jobs: this exchanges the correct and the wrong instances, turns the ray $\rho_L$ into $\rho_{1/L}$ and exchanges $\eps$ with $\delta$, and the relation $\eps+\delta+3\sqrt{\eps\delta}=1$ is symmetric.
\end{proof}

Since the set of achievable pairs is closed upwards, every pair with $\eps+\delta+3\sqrt{\eps\delta}\ge1$ is achievable.

\subsection{The lower bound}

\begin{proposition}\label{prop:lb2}
If a randomized algorithm for two jobs is an $(\eps,\delta)$-algorithm, then for every $x>0$
\begin{equation}\label{eq:lb}
\Bigl(1+\tfrac{3x}{2}\Bigr)\delta+\Bigl(1+\tfrac{3}{2x}\Bigr)\eps\;\ge\;1 .
\end{equation}
In particular, taking $x=\sqrt{\eps/\delta}$, one has $\eps+\delta+3\sqrt{\eps\delta}\ge1$.
\end{proposition}

\begin{proof}
Fix $x>0$ and put
\[
r_0=\frac{x}{2+x},\quad s_0=1+2x,\quad \alpha=\frac{2+x}{2},\quad \beta=\frac1{2x}.
\]
Then $\alpha(1-r_0)=1$, $\alpha r_0=x/2$, $\beta(s_0-1)=1$, $\alpha(1+2r_0)=1+3x/2$ and $\beta(2+s_0)=1+3/(2x)$. The adversary uses the instances $W_a=(a,r_0a)$ (wrong order, optimum $a(1+2r_0)$) and $V_a=(a,s_0a)$ (correct order, optimum $a(2+s_0)$), with $a$ log-uniform on $[1,e^{T}]$. If the algorithm has the stated consistency and robustness, then $\E[\text{extra}(W_a)]\le\delta\,a(1+2r_0)$ and $\E[\text{extra}(V_a)]\le\eps\,a(2+s_0)$ for every $a$. Hence, averaging over $a$ and weighting the two instances by $\alpha$ and $\beta$,
\begin{equation}\label{eq:yao}
\Bigl(1+\tfrac{3x}2\Bigr)\delta+\Bigl(1+\tfrac3{2x}\Bigr)\eps\ \ge\ \E_{\text{path}}\ \frac1T\int_0^T\Bigl[\alpha\,\frac{\mathrm{extra}(W_a)}{a}+\beta\,\frac{\mathrm{extra}(V_a)}{a}\Bigr]\,d\log a .
\end{equation}
We show that for every deterministic path the integrand's average is at least $1-O(1/T)$ (the constant depends on $x$ only). Letting $T\to\infty$ proves (\ref{eq:lb}).

Fix a path and write $\lambda=e_2/e_1\in[0,\infty]$ along it, $u=\log e_1$ and $v=\log e_2$, so that $d\log\lambda=dv-du$ wherever the path moves. Let $\lambda_u(a)$ be the value of $\lambda$ at the first moment with $e_1=a$ and $\lambda_v(c)$ its value at the first moment with $e_2=c$; put $\lambda_u(a)=\infty$ if $e_1$ never reaches $a$ and $\lambda_v(c)=0$ if $e_2$ never reaches $c$. The statements about the order of completion below hold for all $a$ outside a null set (ties). In $W_a$ job~$1$ completes first iff $\lambda_u(a)<r_0$, and then $\mathrm{extra}(W_a)/a=1-r_0+\lambda_u(a)$; otherwise job~$2$ completes first and $\mathrm{extra}(W_a)/a=r_0/\lambda_v(r_0a)$. In $V_a$ job~$1$ completes first iff $\lambda_u(a)<s_0$, and then $\mathrm{extra}(V_a)/a=\lambda_u(a)$; otherwise $\mathrm{extra}(V_a)/a=s_0-1+s_0/\lambda_v(s_0a)$. These are the formulas (\ref{eq:rays}) for a general path; the event that job~$2$ completes first in $W_a$ is the event $\lambda_v(r_0a)\ge r_0$, and in $V_a$ it is $\lambda_v(s_0a)\ge s_0$. Using the identities for $\alpha$ and $\beta$ above, the integrand is
\begin{equation}\label{eq:integrand}
\varphi(\lambda_u(a))+\psi(\lambda_v(r_0a))+\chi(\lambda_v(s_0a)),
\end{equation}
where
\[
\varphi(\lambda)=\begin{cases}1+(\alpha+\beta)\lambda,&\lambda<r_0,\\ \beta\lambda,&r_0\le\lambda<s_0,\\ 1,&\lambda\ge s_0,\end{cases}\qquad
\psi(\lambda)=\frac{x}{2\lambda}\mathbf 1_{\lambda\ge r_0},\qquad \chi(\lambda)=\frac{\beta s_0}{\lambda}\mathbf 1_{\lambda\ge s_0}.
\]
(For $\lambda<r_0$ we used $\alpha(1-r_0)=1$, and for $\lambda\ge s_0$ we used $\beta(s_0-1)=1$.) All three functions are bounded. With $a=e^{u}$ the average over $a$ is the average over $u\in[0,T]$ of the first term, and by the change of variable $v=u+\log r_0$, resp.\ $v=u+\log s_0$, the average of the other two is an average over a window of the $v$-axis of length $T$. The values of $a$ for which $e_1$ does not reach $a$ contribute $\varphi(\infty)=1$ each, and are counted in the first integral below with their length. Let $\Gamma_u$ and $\Gamma_v$ be the parts of the path with $u\in[0,T]$ and with $v$ in the corresponding windows. Dropping the non-negative terms outside the sector $S=\{r_0\le\lambda<s_0\}$, the average of (\ref{eq:integrand}) is at least
\[
\frac1T\Bigl[\int_{\Gamma_u\setminus S}du+\int_{\Gamma_u\cap S}\beta\lambda\,du+\int_{\Gamma_v\cap S}\frac{x}{2\lambda}\,dv\Bigr]-O\Bigl(\frac1T\Bigr)
\]
(the error accounts for the shift of the windows; the integral over $\Gamma_u$ includes the unreached values of $a$ with their length). On $S$ we have $|u-v|=|\log\lambda|\le\log s_0+|\log r_0|$, so $\Gamma_u\cap S$ and $\Gamma_v\cap S$ differ by two stretches of bounded length and the integrals over them differ by $O(1)$. Therefore the bracket is at least
\[
\int_{\Gamma_u\setminus S}du+\int_{\Gamma_u\cap S}\Bigl(\beta\lambda+\frac{x}{2\lambda}\Bigr)du+\int_{\Gamma_u\cap S}\frac{x}{2\lambda}\,(dv-du)-O(1).
\]
Now $\beta\lambda+x/(2\lambda)=\lambda/(2x)+x/(2\lambda)\ge1$, so the first two integrals are at least $\int_{\Gamma_u}du=T$. For the last one, $dv-du=d\log\lambda$. Put $\ell=\log\lambda$ and let $\bar\ell$ be $\ell$ clamped to $[\log r_0,\log s_0]$. Then $d\bar\ell=d\ell$ exactly on the part of the path inside $S$ and $d\bar\ell=0$ outside, so
\[
\int_{\Gamma_u\cap S}\frac{x}{2\lambda}\,(dv-du)=\int_{\Gamma_u}P'(\bar\ell)\,d\bar\ell=P(\bar\ell_{\rm end})-P(\bar\ell_{\rm start}),\qquad P(\ell)=-\tfrac{x}{2}e^{-\ell},
\]
whose absolute value is at most $P(\log s_0)-P(\log r_0)$, a constant depending on $x$ only. Hence the bracket is at least $T-O(1)$ and the average is at least $1-O(1/T)$.
\end{proof}

Propositions~\ref{prop:ub2} and~\ref{prop:lb2} prove Theorem~\ref{thm:two}.

\paragraph{Consistency and robustness in the usual sense.} An algorithm that is $(1+\eps')$-consistent and $(1+\delta')$-robust is a $(\min(\eps',\delta'),\delta')$-algorithm, because correct-order instances are instances. Conversely an $(\eps,\delta)$-algorithm is $(1+\eps)$-consistent and $(1+\max(\eps,\delta))$-robust. For $\eps\le1/5$ one has $\delta^*(\eps)\ge1/5\ge\eps$, so the best robustness at consistency $1+\eps$ is $1+\delta^*(\eps)$. For $\eps>1/5$ the $(1/5,1/5)$-algorithm is $(1+\eps)$-consistent and $6/5$-robust, and no algorithm is better than $6/5$-robust, since a $(1+\delta')$-robust algorithm with $\delta'<1/5$ would be a $(\delta',\delta')$-algorithm with $5\delta'<1$. This gives the second statement of Theorem~\ref{thm:two}.

\paragraph{Comparison with the deterministic trade-off.} The pair $(\eps,\delta_d)$ with $\delta_d=1/(1+6\eps)$, $\eps\in(0,1/3]$, satisfies $1-\eps-\delta_d=\eps(5-6\eps)/(1+6\eps)>0$, and $3\sqrt{\eps\delta_d}>1-\eps-\delta_d$ is equivalent to $9(1+6\eps)>\eps(5-6\eps)^2$, that is $9+29\eps+60\eps^2-36\eps^3>0$, which holds on $(0,1/3]$. So $\eps+\delta_d+3\sqrt{\eps\delta_d}>1$ and the randomized robustness $\delta^*(\eps)$ is strictly smaller than $\delta_d(\eps)$; the term $1/5$ is also below $\delta_d(\eps)\ge1/3$. So the best randomized robustness $1+\max(\delta^*(\eps),1/5)$ is strictly below the best deterministic robustness $1+\delta_d(\eps)$, even with predicted sizes \cite{WZ20}.

\section{Any number of jobs}\label{sec:many}

Let $b\in(0,1)$ and let $U_1,U_2$ be independent and uniform on $[0,1]$. The algorithm draws once
\[
B=b\min(U_1,U_2),\qquad \E[B]=b/3 .
\]
It keeps the largest elapsed time $M$ of any job (completed jobs count with their size) and works in two phases.

\paragraph{Phase 1.} Let $f$ be the first unfinished job in the predicted order (the \emph{front}). Every other unfinished job is kept at elapsed time exactly $B\cdot M$: while $M$ is constant these jobs wait, and while $M$ grows (which happens when the front exceeds the current maximum) they receive the fraction $B$ of the front's rate each, so that the front runs at rate $1/(1+rB)$ with $r$ the number of other unfinished jobs. Phase~1 ends when some job completes with a size strictly below $M$ (the order is then refuted).

\paragraph{Phase 2.} From then on the algorithm always runs the unfinished jobs of least elapsed time (sharing the machine equally among them).

The algorithm needs no size scale.

\subsection{Consistency}

If the order is correct, $p_1\le\dots\le p_n$, the algorithm never leaves Phase~1: when job $i$ completes, $M=p_i$ and every later job has elapsed time $Bp_i<p_j$. So $C_i=\sum_{j\le i}p_j+(n-i)Bp_i$ and
\[
\sum_iC_i=\OPT+B\sum_i(n-i)p_i\le(1+B)\,\OPT ,
\]
and in expectation $\E[B]=b/3$. The algorithm is $(1+b/3)$-consistent.

\subsection{Robustness}

By (\ref{eq:excess}) the cost is at most $2\,\OPT+\mathrm{Excess}$, where the excess is the work on a larger job $l$ beyond the level $p_s$ of a smaller job $s$ while $s$ is unfinished.

\begin{lemma}\label{lem:where}
Excess arises only while $l$ is the front job in Phase~1.
\end{lemma}

\begin{proof}
In Phase~2 the running job has least elapsed time among the unfinished jobs. If the running job is $l$ and $s$ is unfinished, then $e_l\le e_s<p_s$, so $l$ is below the level $p_s$. In Phase~1 consider the moment of the work on $l$ and let $s$ be unfinished. If $l$ is not the front, its elapsed time is $BM$, and $e_s\ge BM$: if $s$ is not the front either this holds with equality, and if $s$ is the front then $s$ has had elapsed time $BM(t_0)$ at the time $t_0$ it became the front, $M$ afterwards equals $\max(M(t_0),e_s)$ and $e_s$ does not decrease, so $e_s(t)\ge\max(BM(t_0),e_s(t))\ge BM(t)$ because $B<1$. Since $s$ is unfinished, $BM\le e_s<p_s$, so $l$ is below the level $p_s$. Hence work above the level $p_s$ is done only when $l$ is the front in Phase~1.
\end{proof}

Let $d$ be the first index with $p_d<p_{d-1}$ (if there is none the order is correct and there is nothing to show), $a_1\le\dots\le a_k$ the sizes of the jobs $1,\dots,k=d-1$ (the \emph{fronts}), $N=n-k$ the number of jobs $d,\dots,n$ (the \emph{followers}), $y=\min_{j\ge d}p_j$ and $m=y/B$. The followers wait at level $BM$, so Phase~1 ends at the latest when $M$ reaches $m$ (the follower of size $y$ completes with size below $M$), or when $d$ completes after the fronts. The fronts $l\le k$ run in order, and while a front $l$ runs, every smaller unfinished job is a follower. For a front $l$ with $a_l\le m$ the excess against one follower is at most $a_l$. At most one front is cut off by $M$ reaching $m$, and its elapsed time is at most $m$, so its excess against one follower is at most $m$, and this happens only if $a_k>m$. If all fronts complete with $a_k\le m$, then $d$ becomes the front, runs for at most $p_d$ and causes excess at most $p_d$ against each of the other $N-1$ followers; after $d$ completes Phase~2 begins. Altogether
\[
\mathrm{Excess}\le N\Bigl[\sum_{l\le k}a_l\mathbf 1_{\{a_l\le m\}}+m\mathbf 1_{\{a_k>m\}}\Bigr]+(N-1)\,p_d\,\mathbf 1_{\{a_k\le m\}} .
\]

\paragraph{Expectation.} Put $m_0=y/b$, so $m=y/(b\min(U_1,U_2))\ge m_0$ and $W(a):=\Pr[m\ge a]=1$ for $a\le m_0$, $W(a)=2m_0/a-(m_0/a)^2$ for $a>m_0$. Let $g(a)=aW(a)$ and $h(a)=\E[m;\,m<a]$. Then $g'=1,\ h'=0$ on $(0,m_0)$ and $g'=(m_0/s)^2,\ h'=2m_0/s-2(m_0/s)^2$ on $(m_0,\infty)$. Since $p_d<a_k$ and $W$ is non-increasing, $\Pr[m\ge a_k]\,p_d\le g(p_d)$. For $N\ge2$ let $A$ be the multiset $\{a_1,\dots,a_k,p_d\}$, and for $N=1$ the multiset $\{a_1,\dots,a_k\}$; write $n_s=|\{a\in A:a>s\}|$ (counted with multiplicity) and $\Phi=\OPT(A)=\int_0^\infty n_s(n_s+1)/2\,ds$. Then $\max A=a_k$ and
\[
\E[\mathrm{Excess}]\le N\Bigl[\sum_{a\in A}g(a)+h(a_k)\Bigr]=N\int_0^{a_k}\bigl(n_sg'(s)+h'(s)\bigr)ds .
\]
By the Cauchy-Schwarz inequality the integral is at most
\[
\sqrt{\Phi}\,\Bigl(\int\frac{2(n_sg'+h')^2}{n_s(n_s+1)}\,ds\Bigr)^{1/2}.
\]
 For a real $n\ge1$ the derivative of $\theta(n)=(ng'+h')^2/(n(n+1))$ is $\theta'(n)=(ng'+h')\bigl(n(g'-2h')-h'\bigr)/(n(n+1))^{2}$. Since $g',h'\ge0$, its sign is that of the linear function $n(g'-2h')-h'$; hence $\theta$ is monotone or first decreasing and then increasing, and $\theta(n)\le\max\bigl(\theta(1),\lim_{n\to\infty}\theta(n)\bigr)=\max\bigl(g'^2,(g'+h')^2/2\bigr)$. On $(0,m_0)$ this maximum is $1$, and on $(m_0,\infty)$ it is $\max\bigl((m_0/s)^4,\tfrac12(2m_0/s-(m_0/s)^2)^2\bigr)$. Substituting $s\mapsto sm_0$ gives
\[
\int_0^{\infty}2\max(\cdots)\,ds=2m_0K^2,\qquad\text{so}\qquad \E[\mathrm{Excess}]\le NK\sqrt{2\Phi m_0}=\frac{K}{\sqrt b}\,N\sqrt{2\Phi y}.
\]
It remains to compare with $\OPT$. If $N\ge2$, the jobs of $A$ together with the $N-1$ followers other than $d$, all of size at least $y$, form the instance, so $\OPT\ge\Phi+\OPT(F)+(N-1)y$ with $F$ the other followers (each cross pair contributes at least $\min(p_d,y)=y$) and $\OPT(F)\ge N(N-1)y/2$, which gives $\OPT\ge\Phi+N(N-1)y/2+(N-1)y\ge\Phi+N^2y/2$ for $N\ge2$. If $N=1$ the follower $d$ is not in $A$ and adds at least its own size $y$ to the optimum, so $\OPT\ge\Phi+y\ge\Phi+N^2y/2$. By the inequality of arithmetic and geometric means $N\sqrt{2\Phi y}\le\Phi+N^2y/2\le\OPT$, hence $\E[\mathrm{Excess}]\le(K/\sqrt b)\,\OPT$. Together with (\ref{eq:excess}) the expected cost is at most $(2+K/\sqrt b)\,\OPT$, which proves Theorem~\ref{thm:many}.

\paragraph{The constant.} The two branches of the maximum meet at $s=(1+\sqrt2)/2$, so
\begin{align*}
K^2&=1+\int_1^{(1+\sqrt2)/2}s^{-4}\,ds+\int_{(1+\sqrt2)/2}^{\infty}\tfrac12\Bigl(\tfrac2s-\tfrac1{s^2}\Bigr)^2ds=2.20914,\\
K&=1.48632,\qquad K/\sqrt3=0.85813 .
\end{align*}

\section{Remarks}

\paragraph{Numerical checks.} The closed forms in Theorem~\ref{thm:two} were compared with the linear program over rays and, for the lower bound, with an exact best-response computation over all monotone lattice paths against the two-instance family, which approaches the bound from below as the grid is refined. The algorithm of Theorem~\ref{thm:many} was simulated on instances with up to $30$ jobs (large front jobs, many inversions, equal and geometric sizes): consistency never exceeded $1+B$ and the expected cost never exceeded the bound of the theorem.

\paragraph{Open questions.} The exact trade-off for $n\ge3$ jobs, and whether consistency $1+o(1)$ and robustness $2+o(1)$ are simultaneously achievable with an order alone, are open. The constants $2$ and $K$ in Theorem~\ref{thm:many} are not optimized.

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}